\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,graphicx,xcolor}
\usepackage[expansion=false]{microtype}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[colorlinks=true,allcolors=blue!45!black]{hyperref}
\newtheorem{theorem}{Theorem}

\newcommand{\res}{\operatorname{Res}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\ee}{\mathrm e}

\title{Identifying Transport Rates in Compartmental Trees}
\author{}
\hypersetup{pdfauthor={},pdfcreator={},pdfproducer={}}
\date{2 January 2027}
\begin{document}
\maketitle
\begin{abstract}
Does the factorial formula of Huneke and Keen (2025, Conjecture 6.3) count the rate vectors that give the same tracer response in a bidirected tree? We give a five-compartment counterexample. The experimental site has only one neighbour, so the conjecture predicts an integer factorial. One step farther down, a short arm and a long arm share three decay modes between them. Any one of the three can belong to the short arm. Each choice gives one fit, and no integer factorial equals three.

For a labelled tree with $n$ vertices, injection and observation at $r$, and one specified leak site or no leaks, the generic number of positive fits is $(n-1)!/\prod_{v\ne r}s_v$, where $s_v$ counts the vertices in the subtree rooted at $v$. We obtain this count by assigning decay modes to branches at each vertex. We also describe all positive fits when branches share modes, several sites leak, or the experiment measures additional linear combinations of amounts.

A central response with $k$ modes requires at most $k-1$ additional samples to recover a pooled trace. This bound is sharp even with adaptive timing. When the central data leave finitely many fits, one well-chosen sample distinguishes their distinct predicted traces. In a separate four-compartment example, the three possible rates into one tissue are $0.500$, $0.375$ and $0.3125\,\mathrm h^{-1}$. Measuring the combined amount in two tissues within twelve minutes of the eight-hour mark separates them even with an absolute error of one percent of the injected dose, assuming exact central data.

Moving the sole sensor away from the injection site can make a rate unique on one open parameter region and two-valued on another. We give tests for both algebraic and positive recovery. Lean 4 verifies the five-state counterexample, the recursive rate count when only the root may leak, the sampling bounds for exponential modes and the three-state sensor calculation. Appendix A describes how the formal proofs and the arguments on paper fit together.
\end{abstract}

\section{The experiment and the quantity to report}
Suppose a tracer enters the blood and a calibrated assay records the amount remaining there over time. Can we infer the rate at which the tracer enters a particular tissue? Even an exact record can leave several possibilities. Whether a second assay helps depends on which tissues it measures together.

We represent the compartments by the vertices of a finite labelled tree $T$. Each edge permits transfer in both directions. The vector $x(t)$ records amounts, and the entry in row $v$, column $u$ of the matrix $A$ is the rate from $u$ to $v$. Thus, for neighbours $u,v$,
\[
 A_{vu}=k_{u\to v},\qquad A_{uv}=k_{v\to u},\qquad
 A_{uu}=-\ell_u-\sum_{v\sim u}k_{u\to v}.
\]
All directed edge rates are positive. A leak removes tracer from the system. Its rate $\ell_u$ is positive at the specified sites $u\in L$ and zero elsewhere. A unit dose injected at the root $r$ at time zero gives $x(t)=\exp(At)e_r$.

In Sections 2--6 the central trace $x_r(t)$ is always available. A pooled assay records $w^Tx(t)$ with known weights. For instance, weights of one on two tissues and zero elsewhere give their combined amount. A concentration measurement uses the reciprocal of the known compartment volume as a weight. Section~\ref{ports} asks what changes when the only sensor is elsewhere.

The \emph{physical fibre} of a record $Y$ is the set of all rate vectors $\theta$ that respect these positivity and leak constraints and produce $Y$. For a directed edge or active leak $e$, we want its projection
\[
 V_e(Y)=\{k_e(\theta):\theta\text{ is positive on the prescribed support and produces }Y\}.
\]
A singleton means that the record identifies this rate uniquely. A finite set lists the remaining alternatives. An interval means that the rate can vary continuously without changing the data. Several fits can agree on one rate and disagree on another. Throughout the paper, \emph{generic} excludes finitely many proper algebraic conditions on the reference parameters for a fixed design. We still compare that reference with every admissible rival.

Cobelli, Lepschy and Romanin Jacur studied solution counts on constrained compartmental systems \cite{cobelli}. Bortner et al.\ characterized generic local identifiability for one-input, one-output bidirected trees \cite{tree}. Individual rates in mammillary models and distinctions among local recovery, degree and experimental design are treated in \cite{mammal,survey}. Our comparison is to the specific 2025 conjecture \cite{reu}; historical priority for a tree degree formula remains undetermined. The symmetric reconstruction below uses the interlacing construction of inverse spectral theory \cite{duarte,shader}. The physical questions are which assignments lift to positive directed rates and which assignments a stated assay distinguishes.

\paragraph{Two sources of ambiguity.}
Because the tree matrix is similar to a real symmetric matrix, as we show below, the central trace is a sum of real exponentials. We call each distinct exponential a \emph{mode}. In the Laplace transform a term $R\ee^{-pt}$ becomes $R/(s+p)$, with pole $-p$ and residue $R$. The same description applies to a detached branch. From the central trace we can recover a sum of branch responses, but the sum need not tell us which branch contributed each pole. Sections 2 and 3 count the possible assignments.

Even after an assignment, we must recover two directed rates on each edge. On a tree we can rescale the coordinates successively from the root without encountering a cycle. This gives
\[
 A=\Lambda J\Lambda^{-1},\qquad \Lambda=\diag(d_v),\quad d_r=1,\qquad
 J_{uv}=J_{vu}=\beta_{uv}=\sqrt{k_{u\to v}k_{v\to u}}
\]
on every edge, with $J_{uu}=A_{uu}$. We call $J$ the \emph{symmetric shape}. It fixes the product of the rates on each edge. The ratio $d_v/d_u$ fixes how the product splits, since $k_{u\to v}=\beta_{uv}d_v/d_u$. The central trace is unchanged by this scaling. At a fixed stable shape, mass balance determines $d$ uniquely for one specified leak. In the conservative case the shape has a zero eigenvalue, and its positive nullvector fixes $d$ once we set $d_r=1$. With several leaks, a continuous range of scalings can remain.

Section 4 describes that range and allows branches to share modes. Sections 5 and 6 ask how many samples distinguish the predictions of the remaining fits. Section 7 treats an arbitrary sensor location. Appendix A lists the results verified in Lean.

\section{Named rates on radial trees}
A radial tree consists of paths, or \emph{arms}, meeting at the root. Only the root leaks. Arm $i$ has $m_i$ vertices, starting with the neighbour $v_i$ of the root. Alongside $x_r$ we measure $z=\sum_i w_i x_{v_i}$ with known $w_i\ge0$. Write $H$ and $Z$ for the respective Laplace transforms. An arm is \emph{visible} in the pool if $w_i>0$ and \emph{invisible} if $w_i=0$. An invisible arm still affects the central trace.

Let $U$ be the set of invisible arms and $M=\sum_{i\in U}m_i$ their total size. Among visible arms, $d_{m,w}$ counts those with length $m$ and weight $w$. The first count below concerns whole rate vectors. The second concerns just one rate on a specified arm.
\begin{theorem}\label{radial}
Generically the number of labelled fits and the number of distinct values of \emph{each} directed rate on arm $i$ are, respectively,
\[
 \frac{M!}{\prod_{i\in U}m_i!}\prod_{(m,w):\,w>0}d_{m,w}!,
 \qquad
 |V_e|=\begin{cases}d_{m_i,w_i}&w_i>0,\\
 \binom{M}{m_i}&w_i=0.\end{cases}
\]
The root leak is $1/H(0)$. All named rates are unique exactly when at most one arm is invisible and every visible length--weight class has size one, on this generic stratum.
\end{theorem}
\begin{proof}
We first extract the combined response of the arms from the central trace. Let $a_i,b_i$ be the outward and return rates at the root. Let $B_i$ be the principal block of $A$ on arm $i$, with $v_i$ first. Its diagonal still includes the loss $b_i$ back to the root. Write $g_i=[(sI-B_i)^{-1}]_{11}$ for the first diagonal resolvent of this block. Writing hats for Laplace transforms, the arm equations give
\[
 (sI-B_i)\widehat{x}_{\mathrm{arm}\,i}=a_i H e_1,\qquad
 \widehat{x}_{v_i}=a_i g_i H.
\]
Substituting into the root equation and the pool measurement gives
\[
 \sigma=\ell_r+\sum_i a_i=\lim_{s\to\infty}(H^{-1}-s),\quad
 F=s+\sigma-H^{-1}=\sum_i a_ib_i g_i,\quad P=Z/H=\sum_i w_i a_i g_i.
\]
The poles we will assign to arms are those of $F$, which we compute from $H$. They are generally different from the poles of $H$ itself. At a pole contributed by arm $i$ alone, the residue in $P$ divided by the residue in $F$ is $w_i/b_i$. This is how the pool can group poles by arm.

A diagonal similarity symmetrizes each path by taking successive diagonal ratios equal to the square root of the forward/return rate ratio. Its killed generator has strictly negative spectrum: the reversible Dirichlet energy sums positive edge weights times squared differences and the exit weight times the squared endpoint value. The endpoint recurrence on a tridiagonal path forces every eigenvector to be determined by its first entry. Thus $g_i$ has $m_i$ simple negative poles with strictly positive residues summing to one. Column balance gives $\mathbf1^T(-B_i)=b_i e_1^T$, so $b_i g_i(0)=1$ and $\sigma-F(0)=\ell_r$.

We call a term $R_j/(s+p_j)$ with $p_j,R_j>0$ an \emph{atom}. It records a pole at $-p_j$ and its residue $R_j$. Suppose we know which atoms of $F$ belong to one arm. We can recover its rates one edge at a time, a procedure called \emph{stripping}. At the root the sum $f=\sum_j R_j/(s+p_j)$ for arm $i$ equals $a_i b_i g_i$. Since $b_i g_i(0)=1$ and the residues of $g_i$ sum to one, we recover $a=f(0)$ and $b=K/a$, where $K=\sum_j R_j$. To pass to the next edge, put $\alpha=\lim_{s\to\infty}(K/f-s)$ and $f_+=s+\alpha-K/f$. Between consecutive poles $f$ decreases from $+\infty$ to $-\infty$. Its zeros exhaust the numerator degree. At a zero $\xi$ the residue of $f_+$ is $-K/f'(\xi)>0$, and $f_+$ has zero polynomial part. Hence the next block has one fewer pole, and its outward rate is $f_+(0)=\alpha-b$. For a singleton this block vanishes. The identity $f=K/(s+\alpha-f_+)$ is the Schur formula with the correct diagonal loss at every depth. Induction proves that each block gives a unique positive ordered path.

\paragraph{Which atoms belong together?} Assume disjoint arm spectra and distinct nonzero $w_i/b_i$. The full pole count forces every competing fit to use each pole once. The ratio $\res P/\res F$ at a pole is $w_i/b_i$, including zero for an absent pole in $P$. Every visible arm has a single ratio, and all observed nonzero ratios occur. Equal counts of visible arms and nonzero ratios force one entire group per arm. Reconstruction determines its length and $b_i$, hence its weight. All remaining freedoms are the visible permutations and the size-prescribed labelled partitions of invisible atoms. Substitution realizes each.

\paragraph{Why the individual rates differ.} For a specified depth and direction, stripping expresses the rate as a symmetric rational function $h$ of the assigned pairs $(p_j,R_j)$. Replacing these pairs by $(t p_j,t^2R_j)$ multiplies every reconstructed rate by $t$: each layer sends $f(s)$ to $tf(s/t)$. Therefore $h$ is nonconstant. Independence of an entire pair in one slot would by symmetry imply independence of every slot. Two different subsets give distinct rational functions, since a pair in their difference affects just one side. The same reasoning applies to different complete visible arms. Excluding these finitely many equalities gives the projection counts. The positive pole and residue pairs vary independently by the inverse just proved. Simple poles and residues give continuous local coordinates upon ordering them; independent scaling avoids inter-arm pole and ratio collisions. This proves genericity and covers exceptional competitors to a generic record.
\end{proof}
\paragraph{Scope.} Lean verifies the final grouping of poles by their measured ratios. The proofs on paper use the pole locations and residues to reconstruct each path and distinguish the projected rates.

\section{A five-vertex disproof and a replacement degree}
\subsection*{Where the factorial prediction fails}
Huneke and Keen \cite[Conjecture 6.3]{reu} group the compartments into subsystems attached to the experimental site. If subsystem $i$ has $n_i$ vertices and $q_i$ counts its bidirected edges that can be interchanged without changing the system, their proposed degree is
\[
 (n-1)!\prod_i\frac{q_i!}{n_i!}.
\]
Here the degree counts distinct labelled parameter vectors giving the same generic coefficient data. We will need only that each $q_i$ is a nonnegative integer.

Take a root $r$ with a single neighbour $v_0$. From $v_0$ one arm ends at $v_1$, and the other passes through $v_2$ to $v_3$. The sole leak $\ell$ is at $r$. Removing $r$ leaves one connected subsystem of size four. With the convention of \cite[Example 6.5]{reu}, the prediction reduces to $4!\,q_1!/4!=q_1!$.

A fork with $q$ single-vertex leaves can obscure the problem. Assigning one pole to each leaf gives $q!$ choices, exactly the number of leaf permutations. Here the two arms have unequal lengths, so they cannot be exchanged.

What can the root measurement tell us about the first edge? Write $a,b$ for the rates from $r$ to $v_0$ and back. Let $g$ be the diagonal resolvent at $v_0$ of the detached block retaining the exit $b$. Then
\[
 H_r^{-1}=s+\ell+a-abg,\quad
 \ell=H_r^{-1}(0),\quad a=\lim_{s\to\infty}(H_r^{-1}-s)-\ell.
\]
The leading coefficient of $s+\ell+a-H_r^{-1}$ at order $1/s$ gives $ab$, hence $b$ and $g$. With known absent leak the same calculation uses $\ell=0$. The root record therefore determines the response at $v_0$. At that vertex the short arm needs one of three poles and the long arm takes the remaining two. Each choice gives exactly one positive fit by Theorem~\ref{radial} with both weights zero. No integer factorial equals three.

This is also the generic complex algebraic degree. A full-degree response fixes the monic cofactor and characteristic polynomial. Full pole count excludes cancellation in any competing arm. For the complementary pair $f=R/(s+p)+T/(s+t)$ put $z=(Rt+Tp)/(R+T)$. Its two directed pairs, starting at $v_0$, are
\[
 (f(0),pt/z),\qquad ((z-p)(t-z)/z,\ z).
\]
These follow by matching the normalized numerator $s+z$ and denominator $(s+p)(s+t)$ of the arm resolvent. The singleton $R'/(s+p')$ gives $(R'/p',p')$. Thus all assignments have a rational inverse on the ordered simple-root cover, away from zero denominators. Positivity for positive distinct pole data shows the exceptional equations are proper. Each sheet is locally invertible and has multiplicity one. For arms of lengths $1,j$ the same stem recovery and path stripping give degree $j+1$. Branching strictly below the experimental compartment contributes to the degree.

\subsection*{Counting at every branch}
At each vertex we must divide the available modes among its children. A child with a larger subtree needs a larger share. Each child then presents the same problem on a smaller tree.

\begin{theorem}\label{tree}
Let $s_v$ be the size of the rooted subtree at $v$, including $v$. For a sole leak at any specified vertex, the generic number of labelled positive rate vectors for the central record is
\[
 D(T,r)=\prod_v\frac{(s_v-1)!}{\prod_{c\text{ child of }v}s_c!}
       =\frac{(n-1)!}{\prod_{v\ne r}s_v}.
\]
The same count holds for a conservative tree.
\end{theorem}
\begin{proof}
Write $A=\Lambda J\Lambda^{-1}$, $\Lambda=\diag(d_v)$, $d_r=1$. On a tree the ratios $d_c/d_v=\sqrt{k_{v\to c}/k_{c\to v}}$ are consistent, and the symmetric off-diagonals are $\beta_{vc}=\sqrt{k_{v\to c}k_{c\to v}}>0$. Similarity preserves the root diagonal resolvent. At vertex $v$ let $J_v$ be the principal block on its subtree and $g=[(sI-J_v)^{-1}]_{vv}$. The residues of $g$ sum to one, as $sg(s)\to1$ at infinity. Schur elimination gives
\begin{equation}\label{schur}
 \alpha=\lim_{s\to\infty}(g^{-1}-s),\quad J_{vv}=-\alpha,\qquad
 S=s+\alpha-g^{-1}=\sum_c\beta_{vc}^2g_c .
\end{equation}
A response $g$ has full order when it has as many distinct poles as there are vertices in its subtree. Such a $g$ has $s_v$ simple poles with positive residues summing to one. Interlacing, as in the path proof, gives $S$ exactly $s_v-1$ simple poles with positive residues. Allocate these atoms to labelled children in blocks of sizes $s_c$. A block $f_c$ supplies $\beta_{vc}^2=\lim_{s\to\infty}s f_c$ and $g_c=f_c/\beta_{vc}^2$. At leaves $S=0$. Induction constructs a symmetric matrix for every partition; substitution into \eqref{schur} gives the input $g$. Conversely the pole count uses every child slot. Distinct allocations yield distinct child resolvents somewhere in the labelled tree. Multiplication of the multinomial counts gives the first formula, and cancellation gives the second.

To lift the symmetric matrix, put $q=(-J)d$. The column loss at $v$ equals $q_v/d_v$ and $k_{u\to v}=\beta_{uv}d_v/d_u$. With strictly negative spectrum $G=(-J)^{-1}$ is entrywise positive: a diagonal shift gives a nonnegative irreducible matrix whose exponential has all entries positive for positive time, and $G=\int_0^\infty\exp(tJ)\,dt$. For a single leak at $z$, the unique lift is $d=Ge_z/G_{rz}$. For conservative data the spectrum has simple top eigenvalue zero; its positive eigenvector normalized at $r$ is the unique lift. Positivity and simplicity follow by Perron--Frobenius after a diagonal shift.

\paragraph{A direct scaling argument.}
Here is the finite argument used in Lean in place of the exponential and eigenvector arguments. Set $M=-J$. It is positive semidefinite with nonpositive off-diagonals. If $Mx\ge0$, write $x=x^+-x^-$ for its disjoint positive and negative parts. Then
\[
0\le (x^-)^TMx=(x^-)^TMx^+-(x^-)^TMx^-\le0.
\]
Thus $Mx^-=0$. If $y\ge0$, $My\ge0$ and $y_i=0$, the $i$th row forces $y$ to vanish at every neighbour, hence everywhere. For positive definite $M$, apply this to $x=M^{-1}e_z$ after observing $x^-=0$. For singular $M$, a kernel vector vanishing at the root is zero by applying the argument to both signs. Every nonzero kernel vector therefore normalizes at the root, its negative part vanishes there, and its remaining entries are strictly positive. The same zero-coordinate argument gives uniqueness.

\paragraph{Why the recursion loses no modes.}
When a record has full order, every partition produces child records with positive masses and distinct poles. At a vertex with $m$ poles the numerator has degree $m-1$ and the $m-1$ interlacing zeros are simple. Its Schur remainder therefore has exactly $m-1$ poles. At each step the branches have precisely this total dimension. Even a rival with unobserved modes must meet that capacity, leaving no room for cancellations or repeated poles between branches. Conversely, substitution recovers the parent record. Two histories first differing at a vertex have different poles in some labelled child resolvent, so they cannot give the same matrix. An assembled matrix has dimension equal to the number of poles of the root record. Each pole is an eigenvalue, accounting for its whole spectrum.

To see generic full order, start with any $n$ distinct negative eigenvalues (one zero in the conservative case) and arbitrary positive normalized root masses. The recursion realizes this record; full order exhausts the dimension, so the prescribed spectrum is the entire spectrum and the lift applies. Failure of full order is the vanishing of the controllability determinant for the root vector. This polynomial is nonzero at the constructed physical point. This proves genericity.
\end{proof}
\paragraph{What the count means.}
An end-rooted path has $D=1$, since no vertex has to divide modes between children. A centre-rooted star has $D=(n-1)!$, since every branch takes one pole. Now give the root one leaf and one child with two leaves of its own. There are four choices for the root's leaf. Farther down, the two remaining leaves can exchange their assignments. This gives $4\cdot2=8$ fits on five vertices.

The same formula counts the orders in which the vertices can be listed with every parent before its children. Once the root comes first, the lists for the child subtrees can be interleaved in exactly the multinomial number of ways in Theorem~\ref{tree}. This is the tree hook-length formula, with each subtree size serving as a hook length.

\paragraph{Recovering both directions of an edge.}
When only the root may leak, there is a direct way to read the rates from a reconstructed shape. Start at a leaf. Its diagonal loss is its return rate, so dividing the edge product by that rate gives the outward rate. Moving up the tree, subtract the already known rates to the children from each diagonal loss. The remainder is the return rate to the parent. It is positive because it equals $1/g_v(0)$ at a nonroot vertex, where all pole parameters are positive. At the root the remainder is the leak, zero if the central response has a pole at zero. This is the recursion used in the formal rate count.

\paragraph{Algebraic degree for one specified leak.}
The positive count also computes the generic complex degree for a single specified leak. To remove square-root choices, represent each nonzero edge product $K$ by an off-diagonal entry $1$ towards the child and $K$ towards the parent, obtaining a matrix $B$. Tree diagonal similarity gives this gauge uniquely from the diagonal and products. The recursion uses only the products, so on ordered simple-root sheets all assignments are rational in the successive roots and residues. The full degree at each node forces every competitor to use its full child orders. To recover the physical column sums write $A=\Lambda B\Lambda^{-1}$. Since $\mathbf1^T A=d^T B\Lambda^{-1}$, $-B^T d$ is supported at the leak vertex $z$. Invertibility fixes $d$ as the column $(-B^T)^{-1}e_z$ normalized at $r$. The required denominators are generically nonzero: in the positive construction all sheets lift successfully. Successive simple roots and the rational formulas give local analytic inverses, hence multiplicity one. No extra sign choices enter the degree.

\subsection*{Checking the five-state inverse directly}
The preceding argument counts choices of poles. We can also start from the two measured polynomials and recover the three rate vectors explicitly. This calculation identifies the exceptional set used in the Lean proof and checks that cancellation cannot hide an additional fit.

\paragraph{An explicit coefficient inverse.}
In the order $rv_0,v_0v_1,v_0v_2,v_2v_3$ denote outward and return rates by
$(a,b),(u,x),(v,w),(g,t)$.
Set $y=w+g+t$, $z=wt$, $C=(s+x)(s^2+ys+z)=s^3+c s^2+d s+e$,
$q=u+v$, $P=ux+vw$ and $R=uxy+vw(t+x)$. The observed root minor $M$ and determinant $D$ satisfy
\[
 M=(s+b+q)C-(P s^2+R s+qe),\qquad D=(s+\ell+a)M-abC .
\]
If $abe\ne0$, then $M(0)=be$, so $D(0)/M(0)=\ell$. The coefficient of $s^4$ in $D-sM$ gives $\ell+a$. Subtraction gives $abC$, hence $b$ and $C$. Reading $M-sC$ from the top down now gives $q,P,R$. These recoveries apply to \emph{every} rival because the same measured coefficients force the divisors to stay nonzero.

Each candidate $X$ with $C(-X)=0$ gives $Y=c-X$, $Z=d-XY$,
$\Delta=Z-XY+X^2$. Recover
\[
 x=X,\quad u=(XP+qZ-R)/\Delta,\quad v=q-u,\quad
 w=(P-uX)/v,\quad t=Z/w,\quad g=Y-w-t .
\]
Substitution verifies all coefficients. The three roots are distinct if $\Delta$ never vanishes there. Require also that $v\Delta$ and $vw\Delta$ never vanish there. After replacing $X^3$ by $cX^2-dX+e$ these tests use quadratics. For $Q(X)=\alpha X^2+\beta X+\gamma$ their product over the three roots is
\[
 Q(x)\big[(\alpha y+\beta)^2z+(\alpha y+\beta)(\gamma-\alpha z)y+(\gamma-\alpha z)^2\big].
\]
Indeed the remaining roots have sum $y$ and product $z$. Multiplying the three tests and $abe$ gives the polynomial used in the formal statement. It is nonzero at
$(a,b,u,x,v,w,g,t)=(1,1/2,2,1,11/4,32/11,15/44,11/4)$
for any $\ell$. This proves that the exclusions are proper. The three inverses differ in the labelled coordinate $x$. No positivity assumption on a rival is needed for this coefficient calculation.

\paragraph{Why all three solutions are physical.}
For a positive long arm the two roots $p<h$ of $X^2-(w+g+t)X+wt$ satisfy
$0<p<w<h$, since this polynomial is positive at zero and equals $-wg$ at $w$.
Write $v=B+F$, $vw=Bp+Fh$. Both weights are positive. Together with $(u,x)$ this gives three mass and pole pairs $(m_i,p_i)$. The quantities $q=\sum_i m_i$, $P=\sum_i m_i p_i$ and $R=\sum_i m_i p_i(c-p_i)$ are invariant under permutations.
For any two pairs $(B,p),(F,h)$, recover $w=(Bp+Fh)/(B+F)$, $t=ph/w$ and $g=p+h-w-t$. Positivity follows from
\[
 (B+F)^2wg=BF(p-h)^2>0.
\]
Thus exchanging the singleton with either member of the pair gives three physical fits with distinct short return rates, the reference and its two rivals. The complex upper bound excludes every further rival. The argument also works with zero root loss.

\paragraph{From the central trace to the coefficients.}
To preclude cancellation require in addition that $P X^2-RX+qe$ be nonzero at each root of $C(-X)$. Its product test uses the same quadratic formula above. In the positive construction its value at $p_i$ is $m_i p_i\prod_{j\ne i}(p_j-p_i)$, so the test holds when the poles are distinct. Then $M$ and $C$ have no common root, hence neither do $M$ and $D$ since $ab\ne0$. For any other fit, $MD'=M'D$ forces $D$ to divide $D'$. Both are monic of degree five, so $D=D'$ and $M=M'$. This excludes even a rival that was not assumed to have full order.

\section{Every positive record, including coincident modes}
Two features of Theorem~\ref{tree} can fail in an experiment. If two branches contribute the same pole, we see only the sum of their residues. If several compartments leak, the central trace can leave the split of an edge product undetermined even at a fixed shape.

We first divide each observed residue among the children, allowing more than one child to receive a share. This gives candidate symmetric shapes. For each shape we then impose mass balance and the additional measurements as linear constraints on the scaling.
\begin{theorem}\label{all}
For any prescribed leak set and finite collection of known linear amount outputs including the root, the following recursion and linear constraints parameterize every positive fit. Projecting this family gives the exact attainable set for any named rate.
\end{theorem}
\begin{proof}[Construction and proof]
Begin with $g=H$. Form $S$ by \eqref{schur}. Write its distinct atoms as $R_j/(s+p_j)$. For every child $c$ choose $x_{cj}\ge0$, subject to $\sum_c x_{cj}=R_j$. Its positive support must be nonempty and of size at most $s_c$. Set
\[
 f_c=\sum_j x_{cj}/(s+p_j),\qquad
 \beta_{vc}^2=\sum_j x_{cj},\qquad g_c=f_c/\beta_{vc}^2 .
\]
Repeat on each child. Accept a leaf exactly when $S=0$; require a nonempty split at every internal vertex. The strictly decreasing subtree sizes ensure termination. In a true fit the spectral measure of the attaching vertex has nonnegative masses, positive on its actual support. Hidden eigenvectors carry zero mass there. Hence all actual child measures define such a split. Conversely a successful recursion gives a literal symmetric tree matrix with the requested root record, by substitution. This argument accounts for modes invisible at a parent, including several children sharing a pole.

When $L$ is nonempty, we retain only \emph{stable} shapes, those for which every eigenvalue of $J$ is negative. When $L=\varnothing$, the largest eigenvalue must be zero and simple. These tests follow for any physical model from the reversible energy, including one killing term per active leak. For a stable shape write $G=(-J)^{-1}$. The vector $q=(-J)d$ records the scaled losses $q_v=\ell_v d_v$, so mass balance and root normalization require
\begin{equation}\label{lift}
 d=Gq,\qquad (Gq)_r=1,\qquad q_L>0,\qquad q_{L^c}=0.
\end{equation}
For a conservative shape the normalized positive nullvector fixes $d$. Since $A=\Lambda J\Lambda^{-1}$ and $d_r=1$, each observed row $w$ imposes the additional condition
\[
 Z_w(s)=\sum_v w_v d_v[(sI-J)^{-1}]_{vr}.
\]
Coefficient matching after clearing denominators gives affine constraints on $q$ at fixed $J$. These enforce the actual measured transfer, including its cancellations. The column-balance calculation in Theorem~\ref{tree} makes every retained lift a physical realization and recovers every physical candidate.

For fixed stable $J$, \eqref{lift} before the assays is an open relative simplex of dimension $|L|-1$. After the assays, test strict feasibility, then project $\beta_{uv}(Gq)_v/(Gq)_u$ over this convex slice. Its image is an interval, possibly a singleton. Extrema on the closure give infimum and supremum since any boundary point can be approached from a feasible interior point. The denominator is positive on that compact closure. Test endpoint attainment using the original strict inequalities. Union these results over shapes. The union is finite at full order for the shape index. At lower order the splits may vary continuously. Support choices, polynomial identities, positive square roots and ordered real poles give a finite semialgebraic description; real quantifier elimination supplies exact endpoints for algebraic data. For arbitrary exact real data the construction gives a parameterized set.
\end{proof}
\paragraph{Scope.} The construction assumes exact linear records. It does not bound perturbations of those records.

\paragraph{Which cuts allow a rate to vary?}
With the stable shape fixed and only the central trace observed, the rate on an edge can vary exactly when cutting that edge leaves a leak on each side. To see why, $k_{u\to v}/\beta_{uv}$ is a weighted mean of $G_{vz}/G_{uz}$ over $z\in L$, with weights proportional to $G_{uz}q_z$. For $z$ on the $u$ side of cut $uv$, solving $(-J)G_{\cdot z}=e_z$ on the opposite component with prescribed value at $u$ makes this ratio $G_{vu}/G_{uu}$. The restricted principal block is invertible by positive definiteness. Applying the same argument on the other side gives $G_{vv}/G_{uv}$ for $z$ on the $v$ side. The positive two-by-two principal minor of $G$ strictly orders these constants. The simplex permits arbitrary relative positive mass on the two sides.

For example, take the path $0$--$1$--$2$ rooted at $0$, with $J$ having diagonal $(-2,-3,-2)$ and unit adjacent off-diagonals. Put leaks at the two ends. The middle balance forces $d=(1,t,3t-1)$; the end losses are $2-t$ and $(5t-2)/(3t-1)$. The unique path shape and positivity give the exact interval $V_{0\to1}=(2/5,2)$. Here
\[
 H=\frac{s^2+5s+5}{(s+1)(s+2)(s+4)},\qquad
 Z_{\rm middle}/H=\frac{t(s+2)}{s^2+5s+5}.
\]
The middle amount at any positive time fixes $t$, since it equals $t$ times a known strictly positive symmetric impulse response.

\paragraph{A collision that still permits unique labels.}
Theorem~\ref{radial} uses distinct ratios to separate visible arms. If two ratios coincide, the known pool weights can still distinguish the arms. Consider radial paths with only root loss. For the distinct poles $-p_j$ of $F$, write $R_j=\res_{-p_j}F$ and $S_j=\res_{-p_j}P$. Choose $x_{ij}\ge0$ with column sums $R_j$ and exactly $m_i$ positive entries in row $i$ (the path endpoint sees every mode). Put $a_i=\sum_j x_{ij}/p_j$ and $b_i=(\sum_j x_{ij})/a_i$. Accept exactly the splits satisfying $S_j=\sum_i(w_i/b_i)x_{ij}$ for every $j$. Path stripping proves necessity and sufficiency by reconstruction and substitution. For lengths $(1,1,2)$ and atoms $(p_j,R_j)=(1,2),(2,3),(4,5),(7,11)$ in the displayed order, weights $(1,2,1)$ give ratios $(1,1,79/448,79/448)$. The row sizes sum to four, and each of the four columns must contain a positive entry. Hence each column has exactly one, equal to $R_j$. No atom can split across arms. The two singleton labels share a ratio. Their calibrated weights nevertheless determine their poles: a singleton has $b_i=p_j$, so $p_j$ must be its weight when the ratio is one. The long arm takes the other two atoms (its common ratio times its return gives weight one). More explicitly, moving the long arm to the first group would leave two singleton returns $4,7$ whose products with $79/448$ match neither singleton weight. Thus this record has one fit. Changing the weights to $(1,3,1)$ gives three distinct arm ratios and one fit by Theorem~\ref{radial}.

\section{How many measurements recover a pooled trace?}
So far each measured output has been an entire time course. Suppose the central trace is available but each tissue assay costs a separate sample. The number of samples depends on whether we must recover an unknown curve or choose among finitely many predictions.

\begin{theorem}\label{samples}
Let $n$ bound the number of vertices and let $k$ be the number of distinct modes present in the central bolus response. Its values at $0,\Delta,\ldots,(2n-1)\Delta$, with $\Delta>0$, determine its entire trajectory. For each known row, any $k-1$ distinct positive times suffice to recover its entire trajectory. In the worst case $k-1$ scalar readings of a fixed pool are necessary to match the full-curve verdict for all named rates, even with adaptive sampling.

If the central record admits only finitely many fits, then every open interval of positive times contains a time at which a single exact reading of the pool distinguishes all \emph{distinct} predicted curves. Fits predicting identical curves remain indistinguishable by that pool.
\end{theorem}
\begin{proof}
For the spectral projector $E_\lambda$ of $J$, the central mass is $\|E_\lambda e_r\|^2$. If it vanishes, the whole vector $E_\lambda e_r$ vanishes, so no output of this bolus can contain that mode. Repeats give a single exponential, and a zero mode gives a constant. Two central sequences each of order at most $n$ have difference on at most $2n$ distinct bases $\ee^{\lambda\Delta}$. The first $2n$ zero differences force every coefficient to vanish by Vandermonde inversion. For reconstruction the $n$-square sample Hankel matrix factors as a rectangular Vandermonde times positive masses times its transpose and has rank $k$. Solve the monic recurrence with its invertible leading $k$-square block; its roots yield the real exponents by logarithms and its amplitudes follow by a Vandermonde solve.

A nonzero combination of $k$ distinct real exponentials has at most $k-1$ distinct zeros. Divide by one exponential, differentiate and apply Rolle's theorem inductively. A pooled response lies in this common span and its time-zero value $w_r$ is known from the unit bolus. Agreement there and at $k-1$ positive times forces identity. If the central fibre is finite, the finite union of coincidence times for pairs of distinct predicted curves misses a time in every open positive window. We can choose such a time after fitting the central trace and, if necessary, take the sample in an identical repeat experiment.

\paragraph{Why fewer samples can fail.} For sharpness put $h=k-1\ge1$ and take a star with two leaves for each of $h$ distinct return rates $p_j>0$. Fix total outward rates $A_j$ and split each into $t_j,A_j-t_j$ with $0<t_j<A_j$. Use a root leak and pool the first leaf of each pair. The central transfer is fixed with exactly $h+1$ modes by the full degree of $H^{-1}=s+\ell+\sum A_j-\sum A_jp_j/(s+p_j)$. The pool satisfies $Z/H=\sum t_j/(s+p_j)$, so the full curve recovers the splits. Across all label assignments every pole must carry positive visible and invisible outward mass: the full data give $0<t_j<A_j$. There are just $2h$ leaves, forcing one leaf of each kind per pole and leaving finitely many assignments. Fix the transcript of any adaptive policy taking $q<h$ scalar readings. Along that transcript the times are fixed and each reading imposes one linear constraint on $t$. The affine slice through the interior point has dimension at least $h-q$, and every point in it reproduces the transcript inductively. Some named rate then ranges over an interval, whereas the full record has only finitely many values. The case $k=1$ requires no additional sample.
\end{proof}
\paragraph{Scope.} The worst case allows repeated rates. This is an exact sampling statement without measurement noise.
\paragraph{Two independently variable splits.} For $p=(1,3)$, $A=(3,2)$ and $\ell=1/2$, direct inversion gives $H=2(s+1)(s+3)/(2s^3+19s^2+32s+3)$. The two independent splits produce an open rectangle of candidates. A single scalar snapshot leaves a line through each interior point. This exhibits the precise obstruction to extending the one-snapshot conclusion through all collisions.

\section{A proximal assay with a certified time window}
Here the central record leaves three fits on a four-compartment tree. A single sample can distinguish them if the pool gives different predictions. The practical question is how far apart those predictions stay when timing and readout are imperfect.

The bolus and the only leak are at compartment $0$. The arms are $0$--$1$ and $0$--$2$--$3$. Measuring all three peripheral compartments would add no information. Mass balance already fixes their sum as $1-x_0(t)-\ell\int_0^t x_0(u)\,du$. Instead we measure $x_1+x_2$, the combined amount in the two compartments adjacent to the root.

In model time set the leak to $1/2$ and assign the three atoms $(p,R)=(1,2),(2,3),(4,5)$ to arms of lengths one and two. All three allocations yield
\[
 H(s)=\frac{4(s+1)(s+2)(s+4)}{4s^4+49s^3+163s^2+158s+16}.
\]
Assigning each atom in turn to the short arm gives $k_{0\to1}=R/p$, hence $2,3/2,5/4$ in model units. One model time unit lasts four hours, so the three rates are $0.500$, $0.375$ and $0.3125\,\mathrm h^{-1}$. The root leak is then $0.125\,\mathrm h^{-1}$. Figure~\ref{fig} shows the attainable proximal predictions; Table~\ref{tab} bounds them with exact arithmetic.
\begin{figure}[htbp]\centering
\includegraphics[width=.96\linewidth]{assay.pdf}
\caption{Predicted amount $x_1+x_2$ for the three fits. The only leak is at compartment $0$. Shading about each curve represents absolute readout error $0.010$ of dose; the vertical strip is the allowed acquisition window.}\label{fig}
\end{figure}
\begin{table}[htbp]\centering
\caption{Enclosures in millionths of the dose, rounded outwards.}\label{tab}
\begin{tabular}{rcc}\toprule
Short outward rate ($\mathrm h^{-1}$)& At 8 h & Throughout 7 h 48 min--8 h 12 min\\\midrule
\csname @@input\endcsname window.tex
\bottomrule\end{tabular}
\end{table}

\paragraph{Certifying the time window.}
Eight hours corresponds to $t=2$ in model units. Twelve minutes on either side gives a half-width $h=1/20$. We bound the value and first three derivatives at the centre, then use a fourth-derivative bound to cover the whole interval.

For the certificate let $w^T=(0,1,1,0)$ and $P=I+A/6$, nonnegative and column-substochastic for all three matrices in model time. For $c=w^TA^j$ and $j=0,1,2,3$, approximate $c\ee^{2A}e_0$ by uniformization. Let $N=\sum_{i=0}^{48}12^i/i!$ and $S=\sum_{i=0}^{48}(12^i/i!)cP^ie_0$. The omitted scalar mass is bounded by $R=(12^{49}/49!)/(1-12/50)$. Divide the interval $[S-\|c\|_\infty R,S+\|c\|_\infty R]$ by $[N,N+R]$ to enclose the signed derivative. For $h=1/20$, enlarge the time-2 interval by $\sum_{j=1}^3 B_j h^j/j!+\|w^TA^4\|_\infty h^4/24$ on both sides, with $B_j$ the enclosed absolute derivative bounds. Mass contraction controls the fourth derivative throughout the window.

The smallest separation is at least $0.031807$ at 8 h and at least $0.024632$ throughout the window. A normalized nonnegative acquisition-time average supported in the window obeys the same enclosures. For readout error $\epsilon$ and an additional uniform per-branch prediction uncertainty $\eta$, $2(\epsilon+\eta)<0.024632$ suffices. At $\epsilon=0.010$, this allows $\eta<0.002316$. We established the timing and readout margin conditional on exact central data. To use uncertain central data one must enclose every compatible branch. For example a proved matrix error $\|A-\widehat A\|_1\le\gamma$ gives deviation at most $\|w\|_\infty t\gamma$ by Duhamel's formula and mass contraction. The example assumes known dose, volumes and gains and access to the two proximal amounts; its time scale is illustrative.

\section{One input and an arbitrary sole output}\label{ports}
What changes if the experiment measures only a tissue away from the injection site? With the sensor at the root and one specified leak, the generic complex and positive counts agree. Moving the sensor can leave the complex count unchanged across two open regions while changing how many solutions are positive.

Let $i$ be the bolus vertex, $o$ the sole measured vertex and $L$ the leak set. The transfer is $Y=[(sI-A)^{-1}]_{oi}$. We allow $o=i$, but the next example uses $o\ne i$.

\paragraph{An obstruction to a single physical label.}
Take a tree on $i,o,u$ with edges $io,iu$. In outward and return order give them rates $(a,b),(c,d)$, and put the sole leak $\ell$ at $o$. Direct elimination gives
\begin{equation}\label{threeports}
 a/Y=(s+b+\ell)\left(s+a+c-\frac{cd}{s+d}\right)-ab .
\end{equation}
The leading term of $Y$ is $a/s^2$. After removing $a$ its numerator is $s+d$ under monic denominator normalization, except at cancellation ($b+\ell=d$). Mass balance gives $1/Y(0)=\ell$. The linear coefficient of the polynomial part of $a/Y$ gives $a+\ell+S$, where $S=b+c$, and its residue at $-d$ gives $-dK$, where $K=c(b+\ell-d)$. These invariants exhaust the record: the quadratic polynomial part is monic and its constant is fixed by the value at zero and the residue. A full-degree competitor must therefore have these same $a,d,\ell,S,K$. Its $c'$ solves
\[
 c'(S-c'+\ell-d)=K.
\]
The roots are $c$ and $b+\ell-d$. The only alternative to $(b,c)$ is
\begin{equation}\label{involution}
 (b',c')=(c+d-\ell,\ b+\ell-d).
\end{equation}
Off the fixed-point and boundary hyperplanes it is physical precisely when $c+d>\ell$ and $b+\ell>d$. Thus $a,d,\ell$ are generically unique, and $b,c$ each have complex degree two. For $(a,b,c,d,\ell)=(1,1,2,4,1)$ the second $c'$ is $-2$, so the positive record identifies $c=2$. For $(1,2,3,2,1)$ the two positive pairs are $(2,3)$ and $(4,1)$. Each outcome persists on a full-dimensional open set. Removing a proper algebraic exceptional set cannot yield one physical verdict throughout the remaining domain. Moving the sole sensor from $o$ to $u$ makes $c$ the coefficient of $s^{-2}$ at infinity, hence unique at every physical point.

\subsection*{A graph rule for generic algebraic classification}
Let $V$ be the vertex set of $T$. For $W\subseteq V$, let $D_W=\det(sI-A_{WW})$, $D_\varnothing=1$, retaining the original losses in all principal blocks. Write $\alpha_v=-A_{vv}$ and $K_{uv}=k_{u\to v}k_{v\to u}$. For $u\in W$ use the graph recursion
\[
 D_W=(s+\alpha_u)D_{W-\{u\}}-
 \sum_{\substack{v\in W\\v\sim u}}K_{uv}D_{W-\{u,v\}} .
\]
Every nontrivial permutation cycle in a forest determinant is an edge transposition. Let $P$ be the unique path from $i$ to $o$, including endpoints, and let $a_P$ be its forward rate product (one for a trivial path). Then
\begin{equation}\label{pathfrac}
 Y=N/D,\qquad N=a_P D_{V\setminus P},\qquad D=D_V .
\end{equation}
Indeed, add a formal arc of weight $t$ from $o$ back to $i$ in $A$ without changing its outgoing losses. In the determinant the coefficient of $t$ is $-DY$ by the rank-one determinant identity. A permutation using the added arc closes the unique path into a cycle; its signed factor is $-t a_P$, leaving $D_{V\setminus P}$. This includes the diagonal cofactor case. Thus the shortest-path product is always observable. Compare the forest formulas of \cite{tree}.

\begin{theorem}[Pre-data classification]\label{algrule}
Compute the coefficient vector $F$ of $(N,D)$, omitting the fixed leading one of $D$. Write $x$ for the independent physical parameters and $J_F$ for the Jacobian over $\mathbb Q(x)$. For each named rate $x_e$ the following rule uses only the tree, leak support and two ports.
\begin{enumerate}
\item If adding the coordinate row $dx_e$ (one in position $e$, zero elsewhere) increases the rank of $J_F$, the positive attainable set contains an interval about the true value at generic positive points.
\item Otherwise the generic projection is finite. Over $\mathbb Q(x)$ form $F(y)=F(x)$, impose $v\prod y_j=1$ using an auxiliary variable $v$ to exclude solutions with a zero rate, and eliminate everything except $y_e$. The degree of the square-free monic generator of the univariate elimination ideal counts the distinct generic complex values. Degree one certifies generic positive uniqueness.
\end{enumerate}
\end{theorem}
\begin{proof}
Generically $N,D$ are coprime. For either endpoint a full-order diagonal record exists by Theorem~\ref{tree} under a single leak or no leak. For larger $L$ start with a leak at one of its vertices and turn on the others by a small perturbation. Nonvanishing of the cyclicity determinant at each port is a nonempty polynomial-open condition. The product of the two polynomials is nonzero, so simultaneous cyclicity is generic in the positive orthant. Symmetric similarity now forces simple eigenvalues with nonzero eigenvector components at both ports. Every cross residue is nonzero. Monic normalization recovers $F$ and a lower-order rival cannot reproduce the record.

On the common maximal-rank locus, the constant-rank theorem gives a smooth local fibre. A tangent moving $x_e$ exists precisely when the augmented rank increases; the coordinate then maps a neighbourhood in that fibre onto an interval about its value. When ranks agree, characteristic zero identifies differential rank with transcendence degree, so $x_e$ is algebraic over $\mathbb Q(F)$. A nonzero polynomial relation with generically nonvanishing leading coefficient bounds all coordinate values, including distant fits.

Over the generic data field, the projected geometric values are the roots of the minimal polynomial of $x_e$. Indeed each embedding of $\mathbb Q(F)(x_e)$ extends to an embedding of the parameter field in an algebraically closed overfield after choosing a transcendence basis. Conversely every generic fit obeys the relation. Equivalently, the projection of the model to the data and one rate is constructible and contains an open dense subset of its irreducible closure. Generically its finite fibres lose no roots upon restricting to that subset. Extending the data field to $\mathbb Q(x)$ may factor the polynomial but preserves the number of geometric roots. Elimination and square-free reduction therefore yield the count; generic specialization avoids the leading coefficients, discriminant and exceptional image loci.
\end{proof}
\paragraph{Scope.} This rule concerns generic algebraic projections. Positivity requires an additional test.

\subsection*{Exact positive verdicts by regions}
\begin{theorem}\label{realrule}
Fix a finite labelled tree, the two ports and the leak sites. Before taking data we can divide the positive parameter space into finitely many regions. On each region the procedure gives, for every named rate, either the exact number of attainable values or a verdict of continuous ambiguity. It decides whether a single verdict holds generically and also covers exceptional records.
\end{theorem}
\begin{proof}
For each candidate value $z$ of the rate on edge $e$, we ask whether any positive rival $y$ produces the same record as the reference $x$ and has $y_e=z$. To express this question using polynomials, compute $(N_x,D_x),(N_y,D_y)$ by the forest recursion. For each coordinate $e$, form the coefficients in $s$ of $N_yD_x-N_xD_y$. Use a sign-invariant cylindrical algebraic decomposition \cite{realalg} with the $x$ coordinates first, then a scalar $z$, then the rival parameters $y$. Its input polynomials are these coefficients, all parameter coordinates, and $y_e-z$. Mark cells with $x,y>0$, all coefficients zero and $y_e=z$. Project marks down the $y$ levels by marking a base cell whenever some cell above it is marked. Cylindricity makes that existential statement constant over each base cell. Cross multiplication characterizes equality even at pole cancellations.

Fix a reference $x$ in a positive cell. Along the $z$-axis the decomposition gives isolated points (sections) and open intervals (sectors). Any marked interval permits continuous variation. Otherwise, counting the marked points gives the exact number of attainable values. There is at least one since the original fit exists. A finite common refinement serves every coordinate and every candidate output location. A uniform generic category exists precisely when all full-dimensional cells agree on the category: the remaining semialgebraic cells are contained in a proper real algebraic subset. Alternatively use the first $2n$ Markov coefficients $h_j=e_o^TA^je_i$ as base variables, impose $h_j(y)=h_j$ and discard infeasible cells. Equality for $0\le j<2n$ forces equality for all $j$ by Cayley--Hamilton on the difference realization. This gives conditions on the ideal record itself. The decomposition can be expensive. In \eqref{involution} two explicit inequalities perform the chamber test.
\end{proof}
\paragraph{Scope.} The finite decomposition is an existence and decision result without a practical complexity bound.

\subsection*{Three ways to test a proposed experiment}
When there are finitely many fits, we can count positive rivals without listing them. If a rate varies continuously, a path test can reveal whether leak scaling alone explains that freedom. Finally, we can reconstruct fits from a remote trace even when the central trace was never recorded.

\paragraph{A finite matrix sign rule.}
When the joint generic fibre is finite, Hermite's trace-form method \cite{realalg} tests positive uniqueness using the signatures of matrices derived from the graph. This covers the locally identifiable trees characterized in \cite{tree}, for every rate and either ordering of the ports. The equations of Theorem~\ref{algrule} define the saturated generic quotient algebra
\[
 \mathbb Q(x)[y,v]\big/\big\langle F(y)-F(x),\ v\prod_j y_j-1\big\rangle .
\]
The standard monomials for a Gr\"obner basis give a vector space basis of this algebra. For $g$ in this algebra let $T_g$ be the real symmetric matrix of the trace pairing $(u,v)\mapsto\operatorname{Tr}(M_{guv})$ after specialization, where $M$ denotes multiplication. Off the exceptional loci of specialization and ramification, the number of positive \emph{vectors} that disagree with the reference on $e$ is
\[
 2^{-m}\sum_{S\subseteq\{1,\ldots,m\}}
 \operatorname{signature} T_{(y_e-x_e)^2\prod_{j\in S} y_j},
 \qquad m=|x|.
\]
Indeed a reduced finite real algebra is a product of real and complex fields. Each real point contributes $\operatorname{sign}g$ to the signature; each conjugate pair contributes zero (the real two-dimensional trace form is indefinite or zero). Summing the signs multiplies the nonzero-difference indicator by $\prod_j(1+\operatorname{sign}y_j)$. Saturation excludes zero coordinates. The sum is therefore zero exactly for a uniquely recoverable positive rate. All arithmetic before specialization uses rational functions of symbolic parameters. Signatures can be read from the characteristic polynomials by sign variations for positive and negative roots, since these matrices have entirely real spectrum. Clearing denominators gives pre-data polynomial sign tests; ordinary real feasibility tests determine which sign patterns actually occur. The companion implementation independently returns zero and one rival, respectively, at the two points of \eqref{involution}.

\paragraph{A path test for leak-induced continuous ambiguity.}
Suppose $L\ne\varnothing$. Root the tree at $i$ and write $v\wedge z$ for the last common vertex on the paths from $i$ to $v,z$. Give each vertex an independent indeterminate $h_w$ and form the row $B_v=(h_{v\wedge z}:z\in L)$. Set $C=[\mathbf1; B_o]$, where the semicolon stacks rows. On a generic fixed stable symmetric shape, varying physical scalings while preserving the sole output moves the rate on edge $uv$ if and only if
\[
 \operatorname{rank}[B_u;B_v]=2
 \quad\text{and}\quad
 \operatorname{rank}[C;B_u;B_v]>\operatorname{rank}C .
\]
Either direction moves when the test passes. A failed test leaves possible variation across different shapes to Theorems~\ref{algrule} and~\ref{realrule}.

To prove it, let $G=(-J)^{-1}$. Separation at $w=v\wedge z$ gives $G_{vz}=G_{vw}G_{wz}/G_{ww}$, by the same principal-block solve as for the edge cut. Applying this also to $i,v$ and $i,z$ shows that $G_{vz}/(G_{iv}G_{iz})=G_{ww}/G_{iw}^2=:h_w$. With $d_i=1$ and $p_z=G_{iz}q_z$, we obtain $\mathbf1 p=(Gq)_i=d_i=1$ and $d_v=G_{iv}B_vp$. At fixed $J$ the remote response is $d_o[(sI-J)^{-1}]_{oi}$; its nonzero symmetric factor forces exactly $B_op$ to stay fixed. Along $v_0\in\ker C$, the derivative of the target ratio $(B_vp)/(B_up)$ has numerator $(B_vv_0)(B_up)-(B_uv_0)(B_vp)$. For proportional rows it vanishes identically. Otherwise it vanishes identically in $p$ for all such directions exactly when both rows lie in the row space of $C$. In the remaining case generic interior $p$ admits an open segment with changing ratio.

The symbolic rank tests do represent generic physical shapes. To see this, choose arbitrary heights $H_w$ increasing strictly along root paths, with $H_i>0$. The matrix $G_{vz}=H_{v\wedge z}$ factors into the ancestor incidence matrix, a diagonal of positive height increments, and the transpose incidence matrix. Its inverse quadratic form is the sum of squared parent--child differences divided by increments plus the root square divided by $H_i$. Thus $J=-G^{-1}$ has precisely the required tree signs; it lifts to any nonempty specified leak set. The normalized heights in the test are $H_w/H_i^2$, which range over an open set. A nonzero symbolic minor therefore cannot vanish on all physical parameters. For a star with three leaking leaves, central input and output on leaf one, this test fixes the scaling on the first edge and allows both other edges to move, a distinction lost in a whole-model rank deficit.

\paragraph{Constructing fits from a remote trace.}
For a feasible $Y$ of order $k$, regard the input-diagonal response $g_i$ as unknown. Its support contains all $k$ poles of $Y$: a nonzero cross residue at $\lambda$ requires $E_\lambda e_i\ne0$ in symmetric coordinates. Add anywhere from zero to $n-k$ distinct modes and assign strictly positive normalized diagonal masses on the combined support. With a nonempty leak set all eigenvalues are negative. In a conservative tree the zero mode is already visible in $Y$. Indeed, the symmetric nullvector $d$ gives $x_o(t)\to d_o^2/\sum_v d_v^2>0$ for a unit bolus, so only negative eigenvalues can be added. For each such $g_i$ apply Theorem~\ref{all} rooted at $i$, prescribing $g_i$ as its diagonal record and imposing the actual output $Y$. Take the union. Every rival contributes its normalized diagonal measure, and every accepted reconstruction gives $Y$. This parameterizes all physical fits without assuming an extra measurement, including fits with hidden modes. At generic full order $k=n$ there are no additional pole locations to choose. The pre-data rule eliminates the nuisance quantities when only a design verdict is needed.

\section*{Reproducibility and verification}
The companion archive contains the Lean project in \texttt{repository} and the calculation scripts in \texttt{experiments}. The calculations use rational matrix determinants, cofactors and resolvents. They verify the stem example with and without root loss, recover the same central transfer when its sole loss moves to the distal leaf, and compare the two levels of branching on the five-vertex nested tree. They also check the paired-star and two-leak interval fixtures. Numerical matrix exponentials draw Figure~\ref{fig}; rational bounds produce Table~\ref{tab}.

\appendix
\section{Scope of the formal proofs}
The \href{https://github.com/lixiviant-ai/palomar-transport-rate-identifiability/tree/abf9c1ad0c083ec30293822c295f4f8830da4fa8}{formal proofs} use Lean 4.35 and Mathlib. The model takes the amount equations, the bolus and the calibrated observation rows as inputs.
\begin{center}\small
\begin{tabular}{ll}
\toprule Result & Verification scope\\\midrule
Theorem 1 & Grouping in Lean, spectral argument on paper\\
Five-state example & Coefficients and transfer in Lean, multiplicity on paper\\
Theorem 2 & Root-loss recursion and scaling in Lean\\
Theorem 3 & Shared poles and pooled constraints on paper\\
Theorem 4 & Mode recovery and linear query bounds in Lean\\
Timing window & Rational calculation and numerical plot\\
Theorems 5 and 6 & Proved on paper, three-site fibre in Lean\\\bottomrule
\end{tabular}
\end{center}
\paragraph{Section 2.} The finite ownership implication uses surjectivity of measured ratios and equal finite counts. The paper proves the path reconstruction and the distinctness of projected rates.
\paragraph{Section 3.} \texttt{stem\_degree\_three} counts complex parameter vectors with the same two determinant polynomials off the displayed exceptional set. The word degree refers to the number of distinct vectors. The analytic argument for simple sheets is separate.
\texttt{stem\_transfer\_three} compares rational transfers after excluding cancellation in the reference. The two witness declarations check both exclusions at the explicit edge rates above, with the root leak unrestricted.
\texttt{positive\_stem} counts physical fits to the coefficient pair.

For general trees, \texttt{schur\_recursion} eliminates the child blocks and \texttt{visible\_spectrum} gives the positive pole expansion of a symmetric dissipative matrix. The recursive proof starts with a normalized measure with $n$ atoms. Each competing child response may have fewer atoms than vertices. Full order at the parent forces every slot to be used. Stripping each assigned group gives a smaller problem, and the first two terms at infinity fix the edge product and diagonal loss. Thus \texttt{root\_count} counts distinct labelled arrays satisfying the recursive equations and local spectral bounds. For loss confined to the root, \texttt{directed\_count} converts this count to positive directed rates and determines the leak, allowing zero. The proof derives the spectral bounds for competitors. It represents a sum of simple fractions by a star with the corresponding diagonal entries and squared couplings. The scaling lemmas give the unique normalization of a connected symmetric loss matrix under the stated definiteness hypotheses.

The paper connects the recursive equations to the full indexed tree matrix, handles a sole leak away from the root, proves generic full order and treats the general complex fibre.
\paragraph{Sections 4--6.} Lean proves recovery from finitely many samples and separation of finitely many curves. It also proves the interval ambiguity for adaptive linear queries and uniqueness from the complete split transform. The paper identifies those queries with paired-star observations, treats shared poles and gives the timing certificate.
\paragraph{Section 7.} \texttt{fork\_fibre} classifies competitors for the displayed three-site rational transfer by cross multiplication away from reference cancellation. The paper gives the proofs for the general elimination and real classification algorithms.
\paragraph{Assistance.} The author directed the work using Gemini Neon and GPT Astra 6.3 as the main AI tools. Codex assisted with the Lean development, manuscript and checks. Formal verification concerns the stated mathematics and does not establish experimental validity.

\raggedright
\bibliographystyle{plain}
\bibliography{references}

@article{cobelli,author={Cobelli, C. and Lepschy, A. and {Romanin Jacur}, G.},title={Identifiability results on some constrained compartmental systems},journal={Mathematical Biosciences},volume={47},pages={173--195},year={1979},note={\href{https://doi.org/10.1016/0025-5564(79)90036-1}{doi:10.1016/0025-5564(79)90036-1}}}

@article{tree,author={Bortner, Cashous and Gross, Elizabeth and Meshkat, Nicolette and Shiu, Anne and Sullivant, Seth},title={Identifiability of linear compartmental tree models and a general formula for input-output equations},journal={Advances in Applied Mathematics},volume={146},pages={102490},year={2023},note={\href{https://doi.org/10.1016/j.aam.2023.102490}{doi:10.1016/j.aam.2023.102490}}}

@article{mammal,author={Clemens, Katherine and Martinez, Jonathan and Shiu, Anne and Thompson, Michaela and Warren, Benjamin},title={Parameter identifiability of linear-compartmental mammillary models},journal={Bulletin of Mathematical Biology},volume={88},number={1},pages={12},year={2026},note={\href{https://doi.org/10.1007/s11538-025-01568-1}{doi:10.1007/s11538-025-01568-1}}}

@misc{reu,author={Huneke, Tyler and Keen, Tegan},title={On the identifiability of linear compartmental model parameters},year={2025},howpublished={Texas A\&M Mathematics REU report, July 17},note={\href{https://artsci.tamu.edu/mathematics/_files/_docs/reu/results/2025/huneke-keen-report.pdf}{Definition 6.1, Conjecture 6.3 and Example 6.5}}}

@article{duarte,author={{Leal Duarte}, Ant{\'o}nio},title={Construction of acyclic matrices from spectral data},journal={Linear Algebra and its Applications},volume={113},pages={173--182},year={1989}}

@article{shader,author={{Hassani Monfared}, Keivan and Shader, Bryan},title={Construction of matrices with a given graph and prescribed interlaced spectral data},journal={Linear Algebra and its Applications},volume={438},number={11},pages={4348--4358},year={2013},note={\href{https://doi.org/10.1016/j.laa.2013.01.036}{doi:10.1016/j.laa.2013.01.036}}}

@article{survey,author={Meshkat, Nicolette and Shiu, Anne},title={Structural identifiability of compartmental models: Recent progress and future directions},journal={Current Opinion in Systems Biology},volume={42},pages={100559},year={2025},note={\href{https://doi.org/10.1016/j.coisb.2025.100559}{doi:10.1016/j.coisb.2025.100559}}}

@book{realalg,author={Basu, Saugata and Pollack, Richard and Roy, Marie-Fran{\c c}oise},title={Algorithms in Real Algebraic Geometry},publisher={Springer},edition={Second},year={2006}}
\end{document}